\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext,amsmath,amsthm,newpxmath,microtype}
\usepackage[margin=28mm,top=27mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{booktabs,tikz,fancyhdr,needspace}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{133952}
\definecolor{teal}{HTML}{006C65}
\usepackage[colorlinks,allcolors=teal,pdftitle={Optimal picking orders for any number of agents under Borda scoring}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\sect}[2]{\par\needspace{8\baselineskip}\bigskip\noindent{\large\bfseries\color{ink}#1\quad #2}\par\nopagebreak\medskip\noindent\ignorespaces}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Optimal picking orders for any number of agents\\[4pt] under Borda scoring\par}
\medskip
{\small Contributed by Vamshi Jandhyala\quad$\cdot$\quad 17 December 2026 (v1: 16 December 2026)}
\\[3pt]
{\footnotesize Preprint v2, not peer reviewed $\cdot$
\href{https://doi.org/10.5281/zenodo.25331230}{doi:10.5281/zenodo.25331230} $\cdot$
\href{https://github.com/jvvk/mathematics/tree/round-robin-borda-v2/round-robin-borda}{\texttt{round-robin-borda-v2}}}
\end{center}
\begin{abstract}
Agents take turns picking their favourite remaining item in a fixed order.
For independent uniform rankings and additive Borda scores, we prove that
the orders maximising expected total welfare are exactly the prefixes of
repeated permutations of all agents. This answers, for sincere play, a
question of Bouveret and Lang repeated by Kalinowski, Narodytska and Walsh. Two exchanges suffice. Depending on
the continuation, we swap the first two turns or interchange two names
throughout the order. The same argument gives optimal orders for a family
of concave and convex rank scores and for independent uniform item values
raised to any common positive power.
\end{abstract}

\sect{1}{Which order should a draft use?}
Three people divide six goods. After $A,B,C$ have each picked once, should
the order repeat or reverse? Reversing gives the last picker a second turn
immediately. Repeating gives the first picker an earlier second choice.
Which arrangement yields more value in total, before anyone's preferences
are known?

Give each person an independent uniform ranking of the six goods, worth
$6,5,\ldots,1$ from best to worst. The expected totals, calculated below,
are
\[
 W(ABCABC)=\frac{1288}{45},\qquad W(ABCCBA)=\frac{2567}{90}.
\]
Repeating wins by just $1/10$. We show that repeating beats every other
continuation of $ABC$, even if one person could receive all the remaining
turns.

In general, let $n\ge1$ agents have independent uniform strict rankings of
$m\ge0$ distinct items. Rank $k$ from the top is worth $m+1-k$.
Values add across items. A policy is any word of length $m$ on the agents,
fixed before rankings are drawn. At each turn the named agent picks the
highest-ranked remaining item. Write $W$ for the expected sum of all
agents' values for the items they receive.

\begin{theorem}\label{main}
A policy maximises $W$ if and only if it is a prefix of a permutation
of all $n$ agents repeated indefinitely.
\end{theorem}

The question goes back to Bouveret and Lang~\cite{BL}. They computed
optimal policies for two agents up to twelve items and for three agents
up to ten, found strict alternation optimal in every case, and wrote that
they did not know whether this holds for every number of agents and items.
Kalinowski, Narodytska and Walsh~\cite[Theorem 1]{KNW} proved it for two
agents and asked again in their Section~7 whether it extends to more.
Walsh~\cite[Section 5]{Walsh} records the case of three or more agents as
open. Theorem~\ref{main} settles it for sincere play and gives a
linear-time construction in the output length, using a cyclic counter.

Neighbouring work asks different questions. Aziz, Kalinowski, Walsh and
Xia~\cite{AKWX} study the welfare a policy can reach when the profile is
known. Celine, Suksompong and Yuen~\cite{CSY} compare recursively balanced
sequences by egalitarian welfare and maximin shares. Anholcer, Bartkowiak,
Bosek and Grytczuk~\cite{ABBG1,ABBG2} ask which orders give allocations
envy-free up to any item for every Borda profile; that is a worst-case
fairness criterion, while ours is the average total.

The difficulty is that a good first choice might leave a poor continuation.
We allow the agents to start with different weights, so the effect of one
turn can be absorbed into the weights for the remaining turns. Two ways
of exchanging agents then suffice to compare a proposed first choice
with the best one.

\sect{2}{A state for each agent}
An early turn matters twice. It brings an immediate reward and it changes
the value of later turns for the same person. The Borda recurrence
of~\cite[Lemma 1]{KNW} lets us record both effects in one number per
agent. We give the derivation to make the probabilistic assumptions explicit.

With $r$ items left, put $c_r=r/(r+1)$. Start each state $s_i$ at one.
When agent $i$ picks, perform the following update and leave every other
state unchanged.
\[
       s_i\ \longleftarrow\ c_r s_i,
       \qquad \text{add the new }s_i\text{ to the running total.}
\]
Let $F_s(w)$ be the resulting total for a word $w$ started at $s$, using
$r=|w|,|w|-1,\ldots,1$. A state is the initial state times the factors at
that person's previous turns. In particular $F_s(w)$ is linear in $s$.

\begin{lemma}\label{reduction}
For a word $w$ of length $m$ and fixed positive weights $s_i$, let
$U_i(w)$ be agent $i$'s total Borda score. Then
\[
             \E\sum_i s_i U_i(w)=(m+1) F_s(w).
\]
\end{lemma}
\begin{proof}
The empty word gives zero. Write $w=av$ and condition on the identity of
the item chosen by $a$. The remaining rankings are independent and
uniform. Indeed, $a$'s top item has been specified, leaving a uniform
order below it. For each other person, the deleted item can be inserted
in any of $m$ positions for each fixed order of the survivors.

Condition further on the full reduced profile. This fixes the future
allocations because play is sincere. Agent $a$ gains $m$ now and keeps
the reduced Borda scores on the surviving items. For $i\ne a$, a
surviving item with reduced score $q$ has original score $q+1$ in
exactly $q$ insertion positions and $q$ otherwise. Thus its conditional
expected score is $(m+1)q/m$. Linearity handles all items of $i$, even
though their changes in score are dependent.

Set $s'_a=c_m s_a$ and $s'_i=s_i$ otherwise. The calculation gives
\[
 \E\sum_i s_i U_i(av)=m s_a+\frac{m+1}{m}\E\sum_i s'_i U_i(v).
\]
Here the expectation on the right uses $m-1$ items. By induction this
equals $m s_a+(m+1)F_{s'}(v)$, as required.
\end{proof}

\noindent
In words, expected welfare is $m+1$ times the running total of the
states. Maximising welfare therefore means choosing who picks so that
the shrinking states add up to as much as possible.
For the opening example, after $ABC$ the states are $6/7,5/6,4/5$.
The next three factors are $3/4,2/3,1/2$. Only $A$ and $C$ trade
places, so the difference in welfare is
\[
 7\left(\frac67-\frac45\right)\left(\frac34-\frac12\right)=\frac1{10}.
\]
For longer continuations, trading places also changes future payoffs.
The next lemma accounts for these by allowing a second kind of exchange.

\sect{3}{Two exchanges}
We prove the stronger statement needed for induction. Initial states may
differ, and the factors in time order may be any strictly decreasing
sequence in $(0,1)$. Call a word greedy if each turn goes to a current
maximum. A possible obstruction is a large future payoff from preserving
a high state. Figure~\ref{ex} shows how to choose between
two exchanges according to the relative size of the future payoffs.

\begin{lemma}\label{greedy}
For positive initial states and strictly decreasing factors in $(0,1)$,
the maximisers of the sum of updated states are exactly the greedy words.
\end{lemma}
\begin{proof}
Induct on the number of turns. The assertion holds for zero or one.
Suppose an optimal word starts with $B$ of state $y$ although $A$ has
maximum state $x>y$. After $B$ picks, $A$ is still a maximum. An optimal
word has an optimal continuation, since any improvement of the latter
improves the whole word. By induction we can choose an optimal continuation
starting with $A$. Thus some optimum has the form $BAw$.

Let the first factors be $a>b$. In the suffix $w$, let $U,V$ be the
contributions of $A,B$ respectively when each starts that suffix at one.
These nonnegative coefficients depend only on the suffix and its factors.
By linearity the two agents together contribute
$ya(1+V)+xb(1+U)$ in $BAw$. All other contributions stay fixed
under either exchange.
\begin{figure}[h]
\centering
\begin{tikzpicture}[font=\small,box/.style={draw=ink,rounded corners=2pt,fill=ink!4,minimum height=8mm,minimum width=21mm},arr/.style={-{Stealth[length=2mm]},thick,teal}]
\node[box] (s) at (0,0) {$B\;A\;w$};
\node[box] (t) at (4.0,.58) {$A\;B\;w$};
\node[box] (u) at (4.0,-.58) {$A\;B\;\tau(w)$};
\draw[arr] (s.east) -- node[above,sloped] {$U\ge V$} (t.west);
\draw[arr] (s.east) -- node[below,sloped] {$U<V$} (u.west);
\node[anchor=west] at (5.3,.58) {Swap the first two turns.};
\node[anchor=west] at (5.3,-.58) {Swap the two names everywhere.};
\end{tikzpicture}
\caption{The transposition $\tau$ exchanges $A$ and $B$. Each branch gives a strict gain.}
\label{ex}
\end{figure}

If $U\ge V$, change $BAw$ to $ABw$. The gain is
\[
       (a-b)\big[x(1+U)-y(1+V)\big]>0.
\]
If $U<V$, transpose the two names throughout. This assigns the larger
coefficient $a(1+V)$ to the higher state $x$. The gain is
\[
       (x-y)\big[a(1+V)-b(1+U)\big]>0.
\]
Either case contradicts optimality. Every optimum therefore starts at a
maximum. An optimum exists by finiteness. Transposing equally weighted
names preserves the total, so each maximum can start an optimum. The
induction hypothesis on the remaining turns proves both directions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Apply the lemmas with all initial states one. Each updated state is
strictly smaller than every state just before that turn. This holds on
the first turn. If it holds on one turn, the updated value is now the
minimum. The next maximum is no larger than the previous maximum and the
next factor is strictly smaller, so their product lies below that minimum.
Thus untouched agents go first, in any order. Thereafter the least
recently served agent is the unique maximum. This is precisely a repeating
permutation, truncated when the goods run out.
\end{proof}

\sect{4}{Other scores and random item values}
What made the state calculation possible was a constant multiplier for
every surviving score. Write $q$ for position counting from the bottom,
starting at one. If the score there is $g(q)$, uniform reinsertion among
$r$ items gives conditional mean
\[
    g(q)+\frac{q}{r}\big(g(q+1)-g(q)\big).
\]
For a positive strictly increasing score this is proportional to $g(q)$ for all
feasible $q$ at every $r$ exactly when the relative increment
$q(g(q+1)-g(q))/g(q)$ is the same for all positive integers $q$. This suggests taking $t>0$ and
\[
      g_t(1)=1,\qquad g_t(q+1)=(1+t/q)g_t(q).
\]
Borda is $t=1$. Successive first differences have ratio $(q+t)/(q+1)$,
so the scores are concave for $0<t<1$ and convex for $t>1$.

\begin{corollary}
Theorem~\ref{main} holds for $g_t$ and for any nonzero finite nonnegative
linear combination of these scores. It also holds for expected total
value if each agent--item value is an independent copy of $Z^t$, where
$Z$ is uniform on $[0,1]$ and $t>0$ is common to all agents.
\end{corollary}
\begin{proof}
The multiplier is $(r+t)/r$. Replace the normalising factor $m+1$ in
Lemma~\ref{reduction} by $g_t(m+1)$ and the update factor by
$g_t(r)/g_t(r+1)=r/(r+t)$. Indeed, the first pick is worth $g_t(m)$
and the multiplier on other agents is $g_t(m+1)/g_t(m)$, giving the
same induction. The new factors strictly decrease in time. Lemma~\ref{greedy}
and the rotation argument apply, and each policy outside the optimal set loses strictly on every component carrying positive weight.

For the value model, conditional on rankings, the expected value of
the $q$th smallest item is $\E Z_{(q)}^t$, with $Z_{(q)}$ the $q$th
uniform order statistic from $m$ draws. Indeed, sorting independent
continuous draws gives a uniform label permutation independent of their
ordered values. Integrating the density
$z^{q-1}(1-z)^{m-q}/\mathrm B(q,m+1-q)$ gives
\[
 \E Z_{(q)}^t
 =\frac{\Gamma(q+t)\Gamma(m+1)}{\Gamma(q)\Gamma(m+1+t)}
 =\frac{g_t(q)}{g_t(m+1)}.
\]
So the expected value at position $q$ is the score $g_t(q)$, scaled by a
factor common to all positions. The assignment depends only on rankings, so summing these conditional
means reduces the problem to the first assertion.
\end{proof}

\small
\noindent\textbf{Scope and verification.}
The general convex-score question in~\cite[Section 5]{KNW} is left open.
Theorem~\ref{main}, including the average over all profiles, was verified in Lean 4.36.0 with Mathlib.
The linked archive contains the source, the checks and a Lean mutation
suite. The main declaration is \texttt{Draft.optimal\_iff\_roundRobin}.
The corollary and the general-factor form of Lemma~\ref{greedy} are proved
here on paper. OpenAI Codex developed the argument, wrote the text and
formalisation, and ran the checks. Anthropic Claude Opus 5.5 reviewed the
argument, ran the literature check and made the revisions of version~2.

\begingroup
\renewcommand{\refname}
\endgroup
\end{document}